\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,left=1.05in,right=1.05in,top=1in,bottom=1in,headheight=15pt,headsep=17pt,footskip=27pt]{geometry}
\usepackage{microtype,graphicx,booktabs,xcolor}
\definecolor{link}{HTML}{145476}
\definecolor{muted}{HTML}{475762}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdftitle={Spectral thresholds and almost-sure extinction},pdfauthor={aravindkarthigeyan},pdfsubject={Entropy games, branching processes and nonexpansive maps}]{hyperref}
\title{Spectral thresholds and almost-sure extinction}
\author{aravindkarthigeyan}
\date{24 December 2026}
\makeatletter
\newcommand{\draftheading}{%
  {\LARGE\bfseries \@title\par}
  \vspace{8pt}
  {\large Polynomial-time algorithms from approximate fixed points\par}
  \vspace{9pt}
  {\small\color{muted}Contributor \enspace \href{https://github.com/aravindkarthigeyan}{\@author}\quad
    \textperiodcentered\quad Research draft \quad \@date}}
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\color{muted}\itshape\leftmark\hfill\normalfont\small\thepage}\vskip5pt\hrule height .3pt}}
  \let\@evenhead\@oddhead}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1}\enspace}

\newcommand{\one}{\mathbf 1}
\newcommand{\AAset}{\mathcal A}
\newcommand{\BBset}{\mathcal B}
\newcommand{\good}{\operatorname{Good}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\code}[1]{\texttt{#1}}
\begin{document}
\thispagestyle{plain}
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{center}
\draftheading
\end{center}
\begin{abstract}
We give deterministic polynomial-time algorithms for two threshold problems.
The first asks whether one choice of the rows of a nonnegative matrix $A$
makes $\rho(AB)<t$ for every choice of the rows of $B$. The second asks
whether a player can force almost-sure extinction in a turn-based branching
game. Both reduce to finding a point of small residual for a nonexpansive
map of a cube. An integer comparison then gives the exact answer, even at
equality. For branching games, the main step is to perturb each mean row
toward one supported offspring vector. The perturbation distinguishes
critical populations with the same mean matrix and opposite survival
behavior. One approximate fixed point suffices for all initial types.
\end{abstract}

\section{Introduction}
Start with one individual. If every individual has exactly one child,
the population survives forever. Suppose instead that each individual
tosses a fair coin, independently, and has either two children or none.
The expected population is still one in every generation, yet extinction
is almost sure.

The mean matrix in both examples is $[1]$. Its spectral radius puts both
processes exactly on the boundary between growth and decay. The difference
appears if we move the mean a little toward an outcome the parent can
actually produce. In the first process the mean must stay at one. In the
second we can move it toward zero.

We prove that the same test works with several types, even when some
types cannot reach others and players choose the offspring laws. The size of the
perturbation can be fixed before either player chooses a strategy.

\begin{theorem}\label{thm:main}
For explicitly listed finite inputs with rational data in binary, the following
problems are decidable in deterministic polynomial time.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Given two compatible nonnegative matrix families with independent
row choices and a rational $t$, decide whether
$\min_{A}\max_{B}\rho(AB)<t$.
\item In a turn-based branching simple stochastic game, determine all types
from which the extinction player can force extinction with probability one.
\end{enumerate}
\end{theorem}

The first problem is the strict comparison underlying entropy games
with independent rows~\cite{asarin}. The second also decides qualitative
termination in one-exit recursive games~\cite{ey}. For both problems we
apply the approximate fixed-point theorem of OpenAI~\cite{fp}.
The point it returns need not be close to any particular fixed point.
The proof shows why a bound on the residual alone decides a strict inequality.

\newpage
\section{The matrix game}\label{sec:matrix}
Let $\AAset$ consist of the $n$-by-$r$ matrices obtained by choosing row $i$
from a finite nonempty list $\AAset_i$. Define the $r$-by-$n$ family
$\BBset$ in the same way. All entries are nonnegative rationals and
$n\ge1$. We write $\rho$ for the usual spectral radius over $\mathbb C$.

Row independence matters. Each of the two matrices
$\operatorname{diag}(1,0)$ and $\operatorname{diag}(0,1)$ has radius one.
If their rows can be chosen independently, the zero matrix is also available.
With $B=I$ the answer at $t=1/2$ changes.

For $t\le0$ the answer is always negative. Otherwise clear denominators by
multiplying the families by positive integers $d,e$, respectively, chosen so
that also $s=d\cdot e\cdot t$ is integral. We now use $\AAset,\BBset$ for the scaled families. If their entries are at most $U_A,U_B$, then $AB$ has integer
entries in $[0,U]$ for $U=rU_AU_B$. For $x>0$ put
\begin{equation}\label{eq:row}
  w_j=\max_{b\in\BBset_j} b\cdot x,\qquad
  F_i(x)=\min_{a\in\AAset_i}a\cdot w.
\end{equation}
Here and below vector inequalities are coordinatewise. Scanning each row
list once computes $F$. It is monotone and positively homogeneous.

\topic{Two inequalities.}
Suppose $\rho(AB)<s$ for one $A$ and every $B$. Choose the rows of $B$ that
attain the maxima in~\eqref{eq:row}. Then $\rho(AB)<s$ and
$F(x)\le ABx$. Conversely, if no such $A$ exists, choose the rows of $A$
attaining the minima. There is a reply $B$ with $\rho(AB)\ge s$.
Since $Bx\le w$ and $A\ge0$, we have $ABx\le F(x)$.

The asymmetry is useful. In the first case $A$ is fixed and $B$ responds
to $x$. In the second case $A$ is chosen from $x$ and $B$ responds to
$A$. Computing $F(x)$ requires neither a winning policy nor an eigenvector.

\topic{Allowing a set of starts.}
For a nonnegative square matrix $M$ and a nonempty set $S$ of indices, let
$R_M(S)$ consist of vertices reachable from $S$ along edges
$i\to j$ with $M_{ij}>0$, allowing paths of length zero. Write
\[
  \good_S(M)\quad\Longleftrightarrow\quad
      \rho(M_{R_M(S),R_M(S)})<s .
\]
For each question with start set $S$, we require the following property of
$F$. For every $x>0$ there is an integer matrix $M$ in $[0,U]^{n\times n}$
satisfying the relevant line of the table.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Answer & Spectral condition & Inequality at $x$\\
\midrule
Yes & $\good_S(M)$ & $F(x)\le Mx$\\
No  & $\neg\good_S(M)$ & $Mx\le F(x)$\\
\bottomrule
\end{tabular}
\end{center}
For the matrix question, $S$ is the full index set. In a branching game
it will be a singleton. Different starts may require different matrices.
We will use the same map $F$ for every start.

\newpage
\section{A strict comparison from a small residual}\label{sec:log}
Fix integers $n,s\ge1$ and $U\ge0$. Throughout this section $F$ maps
positive vectors to nonnegative vectors, is monotone and positively
homogeneous, and satisfies the table in Section~\ref{sec:matrix}.
We first quantify how little we may lower the threshold.

\begin{lemma}[Separation]\label{lem:gap}
Put $L=n!(s+U+1)^n$ and $K=8L$. If $N$ is a nonnegative integer matrix
of order $m\in[1,n]$ with entries at most $U$, then either $\rho(N)=s$
or $|\rho(N)-s|>4/K$.
\end{lemma}
\begin{proof}
The sum of the absolute coefficients of $p(X)=\det((s+X)I-N)$
is at most $m!(s+U+1)^m\le L$, by expanding the determinant.
Perron--Frobenius gives the real root $u=\rho(N)-s$.
If $0<|u|\le1$, divide $p$ by the largest power of $X$ that divides it.
The remaining constant term is a nonzero integer. At $u$ its absolute value
is at most $L|u|$. Hence $|u|\ge1/L$. The case $|u|>1$ is immediate.
\end{proof}

Simply substituting $s$ in the characteristic polynomial could give
zero even when the Perron root is larger. Removing the power of $X$
takes care of that possibility. Set
\[
  \lambda=s-2/K,\qquad \beta=s-3/K,\qquad
  \delta=\frac{1}{4K(s+1)} .
\]
We will use $0<\beta<\lambda$ and
\begin{equation}\label{eq:slack}
  e^\delta\le2,\qquad \beta e^\delta<\lambda,\qquad \lambda e^\delta<s .
\end{equation}
Indeed $e^\delta\le1+2\delta$ and $2s\delta<1/K$.

\topic{The logarithmic map.}
Choose $b$ with $s+U+1\le 2^b$. All logarithms are natural unless
indicated otherwise. Define the integer levels
\begin{equation}\label{eq:levels}
 a=3+n^2+bn,\qquad H=1+a(n+1),\qquad C=H+n(b+1)+2 .
\end{equation}
Since $n!\le 2^{n^2}$, we have $K\le2^a$ and
$\log(2LK^n)\le(n+1)\log K<H$. We want to compare $F(x)$ with
$\lambda x$. To give the coordinates room to grow at different rates,
allow $1\le x_i\le e^C$ and work with $y_i=\log x_i$. The map that
divides $F(x)$ by $\lambda$ and clips it to this box becomes
\begin{equation}\label{eq:log}
  G_i(y)=\min\!\left\{C,\ \log\max\!\left\{1,\frac{F_i(e^y)}{\lambda}\right\}\right\}.
\end{equation}
The exponential acts coordinatewise. If $\norm{y-y'}\le d$, the two
exponential vectors bound one another up to the factor $e^d$.
The same holds after applying $F$, dividing by $\lambda$ and taking the
maximum with one. Taking logs and clipping at $C$ gives
$\norm{G(y)-G(y')}\le d$. This also covers rows that vanish identically.

\begin{theorem}[Threshold test]\label{thm:cut}
Let $y\in[0,C]^n$ satisfy $\norm{G(y)-y}\le\delta$.
For every admissible start set $S$, a yes answer implies $y_i<H$ for all
$i\in S$. A no answer implies $y_i>H$ for at least one $i\in S$.
\end{theorem}

\newpage
\section{Why the threshold test works}\label{sec:proof}
\begin{proof}[Proof of Theorem~\ref{thm:cut}]
Write $x=e^y$ and take the matrix $M$ promised at $x$. Put
$R=R_M(S)$ and $N=M_{R,R}$. The set $R$ contains $S$ and is closed
under outgoing edges. Thus $(Mx)_R=Nx_R$.

\topic{A yes answer.}
Here $F(x)\le Mx$ and $\rho(N)<s$. By Lemma~\ref{lem:gap},
$\rho(N)<\beta$. The upper bound on the residual gives
\[
   x_R\le e^\delta\left(\one+\frac{Nx_R}{\lambda}\right)
        \le 2\one+\frac{Nx_R}{\beta}.
\]
The upper clipping in~\eqref{eq:log} can only improve this inequality.
We need an upper bound on $x_R$ independent of both $y$ and the matrix
that was chosen for it.

Let $c=Ks-3$ and $Q=cI-KN$. Then $Qx_R\le 2c\one$.
Since $\rho(N/\beta)<1$, the inverse of $Q$ is the nonnegative matrix
$c^{-1}\sum_{\ell\ge0}(N/\beta)^\ell$. In particular,
$x_R\le Q^{-1}(2c\one)$. The determinant of $Q$ is a nonzero integer.
In each numerator in Cramer's rule, one column has entries $2c$ and the
other entries have absolute value at most $c+KU$. Writing $m=|R|$ yields
\begin{equation}\label{eq:small}
   x_i\le 2c\,m!(c+KU)^{m-1}\le 2LK^n\qquad(i\in R).
\end{equation}
Taking logarithms gives $y_i<H$ throughout $R$.

\topic{A no answer.}
Now $Mx\le F(x)$ and $\rho(N)\ge s$. Suppose $y_i\le H$ on $S$.
For every edge $i\to j$, integrality gives $e^{y_j}\le F_i(x)$.
It follows that
\[
    y_j-\log s\le G_i(y)\le y_i+\delta.
\]
The first inequality survives clipping because $y_j-\log s\le C$.
This is the reason for working with integer rows. Following a simple path
from $S$ to any $j\in R$ gives
\[
    y_j\le H+n(b+1)=C-2.
\]
Consequently $G_j(y)\le y_j+\delta<C$ on $R$. We have proved, using
only the clipped inequalities, that the upper clip is inactive wherever
we need to remove it. Equation~\eqref{eq:log} now gives
\[
    Nx_R\le F(x)_R\le \lambda e^\delta x_R<s x_R.
\]
This is impossible. Conjugating $N$ by the diagonal matrix with diagonal
$x_R>0$ gives a matrix whose row sums are all strictly less than $s$.
Its spectral radius is therefore strictly less than $s$.
\end{proof}

\topic{The scalar case.}
For $F(x)=rx$ with $r>0$ integral, the map adds $\log(r/\lambda)$
to $y$ and clips the result to $[0,C]$. If $r<s$, then $r<\beta$,
so by~\eqref{eq:slack} the shift is less than $-\delta$. Any point
of residual at most $\delta$ must lie in $[0,\delta]$. If $r=s$,
the shift is already greater than $\delta$, forcing the point into
$[C-\delta,C]$. Had we divided by $s$ instead of $\lambda$, every
point of the interval would have been fixed at equality.

\newpage
\section{Which populations survive?}\label{sec:survival}
Consider a branching process with $n$ types. An individual of type $i$
has $k_{io,j}$ children of type $j$ under outcome $o$, where each
$k_{io,j}$ is a nonnegative integer. The outcomes form a finite list
with probabilities $p_{io}>0$ summing to one. Individuals reproduce
independently. The mean matrix has rows $M_i=\sum_o p_{io}k_{io}$.
Extinction means that some generation is empty.

\begin{center}
\includegraphics[width=.92\linewidth]{offspring.pdf}\par
\vspace{4pt}
\begin{minipage}{.94\linewidth}\small
\textsc{Figure 1.} Two laws for a parent of type $A$. Type $B$ is sterile.
Both mean matrices have rows $(1,1)$ and $(0,0)$. Under Law I there is
always one $A$. Under Law II the $A$ population dies out almost surely,
followed one generation later by the last $B$.
\end{minipage}
\end{center}

The support graph has edges $i\to j$ when $M_{ij}>0$. Within a strongly
connected component $J$, count only children in $J$. Call $J$
\emph{singular} if every supported outcome at every type in $J$ has
exactly one such child. The word refers to the offspring law.

\begin{lemma}\label{lem:survive}
Survival from $i$ has positive probability exactly when $i$ can reach a
component $J$ that is singular or satisfies $\rho(M_{J,J})>1$.
\end{lemma}
\begin{proof}
For $z\in[0,1]^n$ write
\[
    P_i(z)=\sum_o p_{io}\left(1-\prod_j(1-z_j)^{k_{io,j}}\right).
\]
Independence makes $P^\ell(\one)_i$ the probability of a nonempty
generation $\ell$ starting from one $i$. These probabilities decrease
to the survival vector $z^*$. Continuity gives $P(z^*)=z^*$, and
monotonicity gives $z\le z^*$ whenever $z\le P(z)$ in the cube.

First work inside a single component, suppressing external children.
Write $N$ for its mean matrix and $r=\rho(N)$. A singular component
survives with certainty. If $r>1$, take a positive Perron vector $v$ and
choose $z=tv$ with $t>0$ small enough that $z\le\one$ and every
$w=k_{io}\cdot z$ satisfies $w\le1-1/r$. The first two terms of
inclusion--exclusion give
\[
   1-\prod_j(1-z_j)^{k_{io,j}}\ \ge\ w-w^2\ \ge\ w/r.
\]
Averaging shows $P(z)\ge Nz/r=z$, proving positive survival.

\newpage
Conversely, positive survival at one type propagates back along every path,
so inside the component $z^*>0$. The union bound gives
$z^*=P(z^*)\le Nz^*$. If $r\le1$, multiplying by a positive left
Perron vector forces $r=1$ and equality in every row. Equality must hold
for every supported outcome. Two internal children would have a positive
probability of both surviving, making the union bound strict. Thus each
outcome has at most one internal child. Since $N\one\le\one$, pairing
once more with the left vector forces $N\one=\one$. Every outcome
has exactly one internal child.

Finally, internal survival gives survival in the full process from every
ancestor. For the converse, among the reachable components with positive
survival choose one with no successor of positive survival outside itself.
All external children have survival probability zero. Restricting the
fixed-point equation to this component gives a positive fixed point for
its internal process. This proves the claim.
\end{proof}

\section{A perturbation at criticality}\label{sec:pert}
Choose an integer $D\ge1$ such that $DM$ has integral entries in $[0,U_0]$.
For a selection $\sigma$ of one supported outcome per type put
\begin{equation}\label{eq:eta}
 E=8D\,n!(D+U_0+1)^n,\qquad \eta=1/E,\qquad
 M^\sigma_i=(1-\eta)M_i+\eta k_{i,\sigma(i)} .
\end{equation}
This preserves the support graph. A zero mean entry is zero in every
supported outcome, and every positive entry retains a positive fraction
of its mass. Write $R=R_M(\{i\})$.

\begin{theorem}[Perturbation]\label{thm:pert}
Extinction from $i$ is almost sure if and only if some selection $\sigma$
satisfies $\rho(M^\sigma_{R,R})<1$.
\end{theorem}
\begin{proof}
Consider an internal block $N=M_{J,J}$ of radius $r$ and the corresponding
block $N'$ of $M^\sigma$. If $r>1$, apply Lemma~\ref{lem:gap} to $DN$
at threshold $D$. It gives $r>1+4\eta$. Therefore
\[
   \rho(N')\ge(1-\eta)r>(1-\eta)(1+4\eta)>1 ,
\]
since $\eta\le1/8$. If $J$ is singular, every $N'$ has row sums one.
Neither obstruction can be removed by choosing different outcomes.

Suppose now $r\le1$ and $J$ is nonsingular. Choose $v>0$ with $Nv=rv$.
At each $i\in J$ select an outcome minimizing
$\sum_{j\in J} k_{io,j}v_j$. The minimum is at most the expectation,
so $N'v\le rv$. This suffices when $r<1$.

Let $r=1$. If $\rho(N')=1$, a positive left Perron vector of $N'$
forces $N'v=v$. The minimum in each row then equals the expectation.
Every supported outcome must satisfy
\begin{equation}\label{eq:identity}
     \sum_{j\in J} k_{io,j}v_j=v_i .
\end{equation}
Take a type of minimum weight $v_i$. It must have exactly one internal
child, of that same minimum weight. Hence the minimum-weight types are
closed under all internal edges. Strong connectivity makes $v$ constant,
and~\eqref{eq:identity} makes $J$ singular, a contradiction.

Selections on distinct components use disjoint rows. Choose them on
each reachable component as above and arbitrarily elsewhere. In component
order the reachable matrix is block triangular, so its spectral radius
is the maximum of the diagonal block radii. Lemma~\ref{lem:survive}
finishes the proof.
\end{proof}

\newpage
In Figure~1, the first diagonal entry stays at one under Law~I. Under
Law~II, selecting the outcome with just a $B$ gives
\[
 M^{\mathrm I}=\begin{pmatrix}1&1\\0&0\end{pmatrix},\qquad
 M^{\mathrm{II}}=\begin{pmatrix}1-\eta&1\\0&0\end{pmatrix}.
\]
The $B$ child contributes one to the total offspring count under either
law. Since $B$ is sterile, this child has no effect on the spectral radius.

\section{From branching processes to games}\label{sec:game}
Each type now belongs to one of two players, Eve and Sam. For each
individual, its owner chooses an action from a nonempty finite list at
its type. The action specifies an offspring law as in Section~\ref{sec:survival}.
Eve maximizes the probability of extinction and Sam minimizes it.
We use the strategy conventions of~\cite[Section 9]{ey}. Players can
condition choices on the history of the population. A static policy
uses a fixed action at each type the player owns.

Etessami and Yannakakis~\cite[Theorems 9.1 and 9.2]{ey} prove that these
games have a value and both players have optimal deterministic static
policies. Thus the value from $i$ is one exactly when some static policy
$p$ of Eve gives almost-sure extinction against every static policy $q$
of Sam. Indeed, if the value is one, Eve can use her optimal static
policy. Conversely, play $p$ against Sam's optimal static policy. The
extinction probability is then one and is bounded above by the value.

Take a common denominator $D$ for the probabilities of all actions.
Write them as $p_{iao}/D$ with positive integer numerators, and let
$W$ bound the individual offspring counts $k_{iao,j}$. Use $U_0=DW$
in~\eqref{eq:eta}. Set $s=DE$ and form the integer rows
\begin{equation}\label{eq:scaled}
  N_{ia}=\sum_o p_{iao}k_{iao},\qquad
  L_{iao}=(E-1)N_{ia}+D k_{iao}.
\end{equation}
Each such row is a perturbed mean row multiplied by $s$. Each entry is
at most $U=sW$. This single scaling works before $p$ or $q$ is known.

Write $M(p,q,\sigma)$ for the matrix of rows~\eqref{eq:scaled} with the
actions fixed by $p,q$ and the outcomes selected by $\sigma$.
By Theorem~\ref{thm:pert} the question for start $i$ becomes
\begin{equation}\label{eq:order}
   \exists p\ \forall q\ \exists\sigma\qquad
   \good_{\{i\}}\bigl(M(p,q,\sigma)\bigr).
\end{equation}
The last choice is a witness to extinction for the fixed pair of policies.
It can depend on both policies. In the game itself, offspring are always
sampled from the given distribution.

\newpage
\begin{proposition}\label{prop:game}
A single map satisfies the two inequalities of Section~\ref{sec:matrix}
for~\eqref{eq:order} at every starting type. It is given by
\[
  f_{ia}(x)=\min_o L_{iao}\cdot x,\qquad
  F_i(x)=
   \begin{cases}
     \min_a f_{ia}(x)&\text{if Eve owns }i,\\
     \max_a f_{ia}(x)&\text{if Sam owns }i .
   \end{cases}
\]
\end{proposition}
\begin{proof}
Fix $x>0$. If~\eqref{eq:order} holds, take a witnessing $p$ and let Sam
maximize $f_{ia}(x)$ at his types. Take a good selector for this reply.
At Eve's types her chosen action gives at least the minimum, and at Sam's
types the maximum is attained. Every outcome gives at least the inner
minimum. Thus $F(x)\le M(p,q,\sigma)x$.

If~\eqref{eq:order} fails, let Eve minimize $f_{ia}(x)$ at her types.
Some reply makes every selector bad. For this pair of policies take
the outcome attaining each inner minimum. This gives
$M(p,q,\sigma)x\le F(x)$, as required.
\end{proof}

The map is monotone and positively homogeneous. Applying
Theorem~\ref{thm:cut} to each singleton gives all answers from a single
vector. Neither the policies nor the reachable subgraphs are enumerated.

\topic{Who chooses the law?}
Give the owner of $A$ in Figure~1 a choice between the two laws at
each reproduction. Take $D=2$, $W=2$ and $n=2$. Then $E=1568$ and
$s=3136$. For $x>0$ the inner minima for the two actions are
\[
   f_{A,\mathrm I}(x)=3136x_A+3136x_B,\qquad
   f_{A,\mathrm{II}}(x)=3134x_A+3136x_B.
\]
The row at $B$ is zero. If Eve owns $A$, the outer minimum takes
Law~II and both types pass the test. If Sam owns $A$, the outer
maximum takes Law~I. Now extinction is certain only from $B$. Testing
the full matrix at both starts would give the wrong answer at $B$.

\section{The fixed-point computation}\label{sec:fp}
The remaining task is to find a point with the required residual. Work
on $[-1,1]^n$, with the change of variables
\begin{equation}\label{eq:cube}
  y=C(z+\one)/2,\qquad g(z)=2G(y)/C-\one,\qquad k=2+a+b+C .
\end{equation}
The two scale factors cancel in the Lipschitz bound, so $g$ is a
nonexpansive self-map in maximum norm. Since $K\le 2^a$, $s+1\le2^b$
and $C/2\le2^C$, we have
\[
  \norm{g(z)-z}\le2^{-k}\quad\Longrightarrow\quad
  \norm{G(y)-y}\le (C/2)2^{-k}\le\delta .
\]

\newpage
We use the following part of the fixed-point theorem of OpenAI. The
oracle receives a dyadic point in the cube and a requested precision $m$.
It returns a point in the cube on the grid $2^{-m}\mathbb Z^n$, with
maximum error at most $2^{-m}$. We use explicit binary fixed-point
strings for dyadics and unary precision parameters. In particular, an
$m$-bit reply writes all $m$ fractional bits per coordinate.

\begin{theorem}[OpenAI {\cite[Theorem 8]{fp}}]\label{thm:fp}
Given this evaluation oracle for a nonexpansive self-map $g$ of
$[-1,1]^n$, a deterministic algorithm finds a dyadic $z$ in the cube
with $\norm{g(z)-z}\le2^{-k}$ in bit time polynomial in $n,k$,
counting the bits exchanged with the oracle.
\end{theorem}

\topic{Four guard bits.}
The entries of $e^y$ can be large. Even a small error in them might be
magnified by the matrix entries. To avoid paying for this magnification
in the precision estimate, measure the error before applying $F$, in
logarithmic coordinates.

\begin{lemma}\label{lem:guard}
Let $\epsilon=2^{-(m+4)}$. Compute $X$ within $\epsilon$ of $e^y$
in maximum norm. Evaluate $F(X)$ exactly and approximate each
$\log\max\{1,F_i(X)/\lambda\}$ within $\epsilon$. Clip at $C$, rescale
as in~\eqref{eq:cube}, round to the nearest $m$-bit grid point and
project onto the cube. The result meets the oracle specification.
\end{lemma}
\begin{proof}
Each $X_i\ge 1-\epsilon\ge1/2$, so
$\norm{\log X-y}\le 2\epsilon$ by the mean value theorem.
The nonexpansion argument after~\eqref{eq:log} holds for arbitrary
real input vectors, including $\log X$ outside the box. Thus changing
the exponentials costs at most $2\epsilon$ after taking logarithms.
The second approximation contributes at most $\epsilon$.
Clipping cannot enlarge either error. Rescaling multiplies the sum by
$2/C\le2$. Rounding costs at most $2^{-m-1}$, and projection cannot
increase distance to $g(z)$. The total error is at most
$6\epsilon+2^{-m-1}<2^{-m}$.
\end{proof}

\topic{Decoding.}
Write the returned coordinate as $z_i=u_i/2^{m_i}$. For each required
index test the integer inequality
\begin{equation}\label{eq:decode}
 C\bigl(u_i+2^{m_i}\bigr)<2H\,2^{m_i}.
\end{equation}
This is just $y_i<H$. In the matrix game require all the comparisons to
hold. For extinction report exactly the types whose comparison holds.

Any point meeting the requested residual gives the same decisions.
The steps below summarize both algorithms.

\begin{center}
\begin{minipage}{.975\linewidth}
\hrule\smallskip
\textbf{Algorithm 1.}\enspace Strict comparison and almost-sure extinction
\smallskip\hrule
\begin{enumerate}
\setlength{\itemsep}{3pt}
\item For matrices with $t\le0$, return no. Otherwise form $F,s,U$
by~\eqref{eq:row} for matrices or Proposition~\ref{prop:game} for a branching game.
\item Choose the least $b$ with $s+U+1\le2^b$. Compute
$\lambda,H,C,k$ as in Sections~\ref{sec:log} and~\ref{sec:fp}.
\item Run the algorithm of Theorem~\ref{thm:fp} on~\eqref{eq:cube} at precision $k$.
Use Lemma~\ref{lem:guard} to answer its queries.
\item Form the set $T$ of indices satisfying~\eqref{eq:decode}.
Return $T$ for extinction, or test $T=\{1,\ldots,n\}$ for matrices.
\end{enumerate}
\hrule
\end{minipage}
\end{center}

\newpage
\section{Bit complexity}\label{sec:bits}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The row constructions and Theorem~\ref{thm:cut} prove correctness
once the search returns a valid point. We bound the computation in terms
of the total length of the explicit lists, with all integers in binary and
rational numbers given by numerator and denominator.

\topic{Preparing the query.}
A product of denominators has bit length at most the sum of their bit
lengths plus one. Use such products for the common denominators and
include the denominator of $t$ in $d$ in the matrix case. Computing
$s,U$ in Section~\ref{sec:matrix} takes polynomial time.

In the branching game take $a_0$ with $D+DW+1\le2^{a_0}$, choosing the
least such integer. Since $n!\le2^{n^2}$ and $D,W+1\le2^{a_0}$,
the threshold $s=DE$ from~\eqref{eq:eta} satisfies
\[
     s+sW+1 \le 2^{\,4+n^2+a_0 n+3a_0}.
\]
Thus the transformed rows have polynomial bit length even with binary
offspring counts. The scale $K=8n!(s+U+1)^n$ used in the fixed-point
computation is calculated \emph{after} this transformation.
Choose the least $b$ with $s+U+1\le2^b$. The integers $H,C,k$ are
polynomial in the original input length, even when written in unary.

\topic{Exponentials.}
For $0\le y_i\le C$ sum the terms of the exponential series of degrees
$0$ through $N-1$, with $N=\max\{6\lceil y_i\rceil,m+6\}$.
The first omitted term is at most $(e y_i/N)^N\le2^{-N}$ and successive
ratios are at most $1/6$. Flooring the sum to $m+6$ fractional bits
therefore leaves error less than $2^{-(m+4)}$. A common denominator is
$N!$ times the $N$th power of the denominator of $y_i$. Its bit length
is polynomial in the query and input lengths. The integer part of the sum
uses $O(C+1)$ bits.

In~\eqref{eq:row} both scans use the same dyadic denominator,
since multiplication by a scaled entry is multiplication by an integer.
The same holds for the outcome scan in Proposition~\ref{prop:game}.
Each sum adds at most the logarithm of the number of summands, rounded
up, to the largest bit length. Dividing by $\lambda$ then produces
a rational of polynomial bit length.

\topic{Logarithms.}
For a rational $w\ge1$ write $w=2^j v$ with $1\le v<2$ using bit lengths
and a comparison. For $u=v,2$ put $t_u=(u-1)/(u+1)$. Use
\[
 \log u=2\sum_{\ell=0}^{N-1}\frac{t_u^{2\ell+1}}{2\ell+1}+R_N,
 \qquad 0\le R_N\le\frac{2(1/3)^{2N+1}}{1-1/9}<2^{-N}.
\]
Take $N=m+6+\lceil\log_2(j+2)\rceil$ to compute $j\log 2+\log v$.
The denominator of $t_u$ to the power $2N+1$ times the product of the
first $N$ odd integers clears the sum. Again the bit lengths are polynomial.

Thus each call costs polynomial time in the input length, the query
length and $m$, and Lemma~\ref{lem:guard} certifies its accuracy.
Theorem~\ref{thm:fp} bounds the number and length of the calls. The final
shifts in~\eqref{eq:decode} cost polynomial time in the explicit dyadic
output length. This proves both claims.
\end{proof}

\newpage
\section{Consequences for games}\label{sec:applications}
\topic{Entropy games.}
In an entropy game, Despot and Tribune alternately choose actions.
An action can leave several possible successors. Despot seeks to minimize
the exponential growth rate of the number of possible plays and Tribune
seeks to maximize it. With positional choices fixed, the two transition
matrices record the possible successors of each action. One round
corresponds to the product $AB$.

For growth counted over all initial Despot states, the number of paths of $\ell$
rounds is the sum of the entries of $(AB)^\ell$. Its $\ell$th root tends
to $\rho(AB)$ by the spectral radius formula. Asarin et al.~\cite{asarin}
prove the minimax identity for independent rows and optimality of constant
strategies in the matrix multiplication game and positional strategies in
the entropy game. Theorem~\ref{thm:main} therefore decides the strict
threshold for this growth factor. We compare the growth factor itself with a rational threshold.
A bound given in logarithmic units would require additional care with
the threshold encoding.

The same authors placed the strict threshold problem in
$\mathsf{NP}\cap\mathsf{coNP}$. Akian et al.~\cite{operator} give a
polynomial-time algorithm when the number of Despot states with a
nontrivial choice is fixed. Allamigeon et al.~\cite{rank} give polynomial
bounds for the original entropy games at fixed rank. Those algorithms
also address strategy computation. Our comparison allows the rank and
the number of choices to grow with the input.

\topic{Recursive games.}
For one player, the algorithms of Etessami, Stewart and
Yannakakis~\cite{mdp} treat quantitative approximation as well as
qualitative questions. Our two-player argument uses the special role of
the endpoint one. It would not distinguish two extinction probabilities
strictly between zero and one.

\begin{corollary}\label{cor:recursive}
In a one-exit recursive simple stochastic game, deciding whether the
termination value of a given vertex is one takes deterministic polynomial time.
\end{corollary}
\begin{proof}
Apply the polynomial construction of Etessami and
Yannakakis~\cite[Theorem 9.2, part 2]{ey}. It assigns to the vertex
a type of a branching game with the same extinction value as the
termination value at the vertex. Apply Theorem~\ref{thm:main}.
\end{proof}

\topic{Recovering a witnessing policy.}
Suppose the answer is yes. In the branching case fix one winning initial
type. Take one row of $A$ or one type owned by Eve and split its menu
in half. Run the test again with only the first half available. Keep that
half if the answer is yes. Otherwise every winning static choice must
use the other half, so we keep it. Repeat until all these menus are singletons. This takes
at most $\sum_i\lceil\log_2 d_i\rceil$ additional decisions for menu
sizes $d_i$. In the branching case the resulting restricted game still
has value one. Its only policy for Eve therefore wins against unrestricted
opposition. The same restriction argument applies to the first player's
matrix, using constant optimality in the restricted game.

\newpage
\section{Scope of the formal proof}\label{sec:lean}
The Lean 4.34.1 development uses a positive test vector to define an upper
spectral bound, then proves agreement with Mathlib's complex spectral
radius. The main statements take a dyadic point satisfying the specified
residual inequality. They quantify over every such answer. The table
lists the corresponding declarations, with the common \code{Spectral}
namespace omitted.

\begin{center}
\small
\begin{tabular}{@{}p{.435\linewidth}p{.52\linewidth}@{}}
\toprule
Statement & Lean declaration\\
\midrule
Identification of the radius & \code{rad\_eq\_spectralRadius}\\
Separation and the inverse bound & \code{eigenvalue\_gap\_padded}, \code{low\_region\_bound}\\
Nonexpansion and integer decision & \code{unitMap\_nonexpanding}, \code{unit\_classify\_dyadic}\\
Matrix comparison & \code{entropy\_decode}\\
Survival and perturbation & \code{Branch.Law.survival\_criterion}\newline
\code{Branch.Law.extinction\_iff\_below}\\
Extinction for static policies & \code{Branch.Game.branching\_decode}\\
Accuracy of an oracle reply & \code{unit\_oracle\_precision}\\
\bottomrule
\end{tabular}
\end{center}

The proof of \code{unit\_query\_dyadic\_exists} rounds a real fixed
point to $k+1$ fractional bits. Nonexpansion bounds the residual by
twice the rounding error. The accompanying \code{Bridge.lean} derives
bounds on the signed numerators and composes existence with both decoders.

Lean defines survival by a limit of finite-generation probabilities.
The identification with survival on infinite histories, the strategy
theorems and Theorem~\ref{thm:fp} lie outside the formalization.
The bit complexity proof in Section~\ref{sec:bits} and the applications
in Section~\ref{sec:applications} are also informal.

{\small\itshape An AI assistant drafted this manuscript from the supplied
Lean proofs and the references below.\par}

\end{document}